\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The saturation function of triangular 3 x 3 patterns}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\newcommand{\sat}{\operatorname{sat}}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\board}[2]{\draw[gray!55] (0,0) grid (#1,#2);}
\newcommand{\one}[2]{\fill (#1-0.5,#2-0.5) circle (0.17);}
\newcommand{\cellname}[3]{\node at (#1-0.5,#2-0.5) {\scriptsize$#3$};}
\newcommand{\zerocell}[2]{\draw[thick] (#1-0.92,#2-0.92) rectangle (#1-0.08,#2-0.08);}
\newcommand{\pD}[2]{\fill (#1,#2) circle (0.1);}
\newcommand{\pM}[2]{\filldraw[fill=white] (#1,#2) circle (0.1);}
\newcommand{\pO}[2]{\filldraw[fill=white] (#1-0.11,#2-0.11) rectangle (#1+0.11,#2+0.11);}

\title[Saturation for triangular patterns]{The saturation function of triangular $3\times3$ patterns}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A 0-1 matrix $M$ contains a 0-1 matrix $P$ if one can obtain $P$ from $M$ by deleting rows and columns and changing
ones to zeros. If $M$ does not contain $P$, but contains it as soon as any zero of $M$ is changed to a one, then $M$
is called $P$-saturated. The saturation function $\mathrm{sat}(m,n,P)$ is the smallest number of ones in a
$P$-saturated $m\times n$ matrix. Brahms, Duan, Geneson and Greene conjectured in 2025 that
$\mathrm{sat}(m,n,T)=2m+2n-4$ for all $m,n\ge3$ and every triangular $3\times3$ matrix $T$ with ones on the diagonal.
For the identity matrix this was known, by work of Herzog and Trung (1992) and of Brualdi and Cao (2021). We prove the
conjecture. We also show that all $T$-saturated $m\times n$ matrices have the same number of ones, as for the identity
matrix, if and only if $m=3$ or $n=3$ or the corner entry of $T$ farthest from the diagonal is $0$. For triangular
$k\times k$ patterns the corresponding formula is $(k-1)(m+n-k+1)$. A theorem of Fulek and Keszegh allows us to prove it
for two series of patterns. For $k=4$ it fails for $42$ of the $64$ upper triangular patterns with ones on the diagonal,
and for the other $22$ it agrees with all values that we computed.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Saturated matrices}

All matrices in this paper have entries $0$ and $1$. A matrix $M$ \emph{contains} a matrix $P\ne0$, which is called
the \emph{pattern}, if one can obtain $P$ from $M$ by deleting rows and columns and changing ones to zeros. Otherwise
$M$ \emph{avoids} $P$. The matrix $M$ is \emph{$P$-saturated} if it avoids $P$, but contains $P$ as soon as any of its
zeros is changed to a one. Let $\sat(m,n,P)$ be the smallest and $\ex(m,n,P)$ the largest number of ones in a
$P$-saturated matrix with $m$ rows and $n$ columns. If a matrix avoids $P$, we can change zeros to ones until it is
$P$-saturated. So $\ex(m,n,P)$ is also the largest number of ones in any $m\times n$ matrix that avoids $P$.

A matrix is \emph{triangular} if all entries on one side of the diagonal are $0$. We are concerned with triangular
patterns that have only ones on the diagonal. For three rows and columns these are the eight matrices
\begin{equation}\label{eq:T}
  T=\begin{pmatrix}1&t_{12}&t_{13}\\0&1&t_{23}\\0&0&1\end{pmatrix},\qquad t_{12},t_{13},t_{23}\in\{0,1\},
\end{equation}
and their transposes. Figure~\ref{fig:first}(b) shows a matrix with four rows and columns and with $12$ ones that is
$T$-saturated for all eight of them. It has four zeros. If the zero with the square is changed to a one, the cells
with the letters form a copy of the pattern with $t_{12}=t_{13}=t_{23}=1$, and therefore of all eight patterns.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.62]
  \foreach \c in {1,2,3} {\draw[gray!55] (\c,0.4) -- (\c,3.5);}
  \foreach \r in {1,2,3} {\draw[gray!55] (0.4,\r) -- (3.5,\r);}
  \foreach \c/\r/\name in {1/3/A,2/3/B,3/3/C,2/2/P,3/2/E,3/1/Z} {\node[fill=white,inner sep=1.5pt] at (\c,\r) {$\name$};}
  \foreach \c in {1,2,3} {\node at (\c,0) {\scriptsize$x_{\c}$}; \node at (0,\c) {\scriptsize$y_{\c}$};}
  \node at (2,-0.9) {(a)};
  \begin{scope}[xshift=6cm,yshift=0cm]
    \board{4}{4}
    \foreach \c/\r in {1/1,2/1,3/1,4/1,1/2,1/3,2/3} {\one{\c}{\r}}
    \cellname{2}{4}{A}\cellname{3}{4}{B}\cellname{4}{4}{C}\cellname{4}{3}{E}\cellname{4}{2}{Z}
    \zerocell{3}{3}\cellname{3}{3}{P}
    \node at (2,-0.9) {(b)};
  \end{scope}
  \begin{scope}[xshift=13cm,yshift=0cm]
    \board{6}{5}
    \foreach \c in {1,...,6} {\one{\c}{1}\one{\c}{2}}
    \foreach \r in {3,4,5} {\one{5}{\r}\one{6}{\r}}
    \node at (3,-0.9) {(c)};
  \end{scope}
\end{tikzpicture}
\caption{(a) The names of the entries of $T$. (b) A matrix that is saturated for all eight patterns \eqref{eq:T}. (c)
The saturated matrix with two full rows and two full columns, for $m=5$ and $n=6$.}\label{fig:first}
\end{figure}

\subsection{The question}

This paper answers the first part of the following question, which is quoted word for word.

\begin{question}[Brahms, Duan, Geneson and Greene {\cite[Problem 8.2]{BDGG}}]\label{q:source}
Let $T$ be any $k\times k$ triangular 0-1 matrix with all ones on the diagonal. If $k=3$, we conjecture that
$\sat(m,n,T)=2m+2n-4$ for $m,n\ge3$. For $k>3$, what conditions need to be placed to ensure that
$\sat(m,n,T)=(k-1)(m+n-k+1)$ for $m,n\ge k$?
\end{question}

The evidence in \cite{BDGG} consists of the values $8$, $10$, $12$ and $14$ for $(m,n)=(3,3)$, $(3,4)$, $(4,4)$ and
$(4,5)$, which were found with an integer linear program and are the same for all patterns \eqref{eq:T}.

\subsection{What was known}

For the identity matrix $I_k$ all saturated matrices have the same number of ones,
\begin{equation}\label{eq:BC}
  \sat(m,n,I_k)=\ex(m,n,I_k)=(k-1)(m+n-k+1)\qquad(m,n\ge k).
\end{equation}
This was first found in commutative algebra. The sets of cells that contain no copy of $I_k$ form a simplicial complex
that belongs to the ideal of the $k\times k$ minors of a matrix of indeterminates. Its facets, which are the
$I_k$-saturated matrices, are the unions of $k-1$ disjoint paths with fixed ends, and every such union has
$(k-1)(m+n-k+1)$ cells. The proof is due to Herzog and Trung \cite{HT} in 1992 (quoted from the survey \cite[Proposition
6.4 and the text after it]{BrC}). Brualdi and Cao \cite{BC} found \eqref{eq:BC} again and began the study of saturated 0-1
matrices.

Fulek and Keszegh \cite{FK} introduced the function $\sat$. They proved that for a fixed pattern $P$ the numbers
$\sat(n,n,P)$ are either bounded or of the order $n$, and that
\begin{equation}\label{eq:FKupper}
  \sat(m,n,P)\le(k-1)n+(l-1)m-(k-1)(l-1)
\end{equation}
for every pattern $P$ with $k$ rows and $l$ columns \cite[Theorem 1.3]{FK}. For $k=l=3$ the right side is $2m+2n-4$.
So the first part of Question~\ref{q:source} asks for the lower bound. The result \eqref{eq:BC} for $I_3$ does not
help for the other patterns \eqref{eq:T}. They contain $I_3$, but, unlike $\ex$, the function $\sat$ is not monotone:
if ones are added to a pattern, its values can become smaller or larger \cite[Section 1]{FK}. For which permutation
matrices $P$ the numbers $\sat(n,n,P)$ are bounded was found by Berendsohn \cite{Berendsohn}. Exact values are known
for few patterns only.

For $k\ge4$ the formula in Question~\ref{q:source} is not true for all triangular patterns. In \cite{BDGG} it is shown
by computation that $\sat(5,5,P)=20$, while $(k-1)(m+n-k+1)=21$, for the matrix $P$ that one obtains from $I_4$ by
changing the entry in the upper right corner to $1$.

\subsection{Results}

\begin{theorem}\label{thm:main}
Let $T$ be a triangular $3\times3$ matrix with ones on the diagonal, and let $m,n\ge3$. Then
\[
  \sat(m,n,T)=2m+2n-4.
\]
\end{theorem}

The second theorem tells when all saturated matrices have the same number of ones.

\begin{theorem}\label{thm:ex}
Let $T$ be one of the matrices \eqref{eq:T}, and let $m,n\ge3$. If $t_{13}=0$ or $m=3$ or $n=3$, then every
$T$-saturated $m\times n$ matrix has exactly $2m+2n-4$ ones, so $\ex(m,n,T)=2m+2n-4$. If $t_{13}=1$ and $m,n\ge4$,
then $\ex(m,n,T)\ge2m+2n-3$.
\end{theorem}

Fulek and Keszegh showed how the functions $\sat$ and $\ex$ change if a pattern that ends with a single one in the
lower right corner is extended by another such one. With Theorem~\ref{thm:ex} this gives the following partial answer
to the second part of Question~\ref{q:source}.

\begin{corollary}\label{cor:k}
Let $k\ge3$, and let $T$ be the matrix that one obtains from $I_k$ by changing the entry $(1,2)$ or the entry
$(k-1,k)$ to $1$. Then $\sat(m,n,T)=\ex(m,n,T)=(k-1)(m+n-k+1)$ for all $m,n\ge k$.
\end{corollary}

For $k=4$ we show in Proposition~\ref{prop:four} that the formula fails for $42$ of the $64$ upper triangular patterns
with ones on the diagonal. For the other $22$ patterns, which are listed there, it is true for all small $m$ and $n$
that we could test, and we do not know whether it is always true.

\subsection{The idea of the proof}

Let $M$ be a $T$-saturated matrix. Every row of $M$ contains a leftmost one and every column a lowest one. For most
patterns these are $m+n-1$ different ones, and it remains to find $m+n-3$ others. The others form a set $D$. If
$t_{13}=1$, we regard $D$ as the set of edges of a bipartite graph between the columns except the first one and the
rows except the lowest one, and we show that this graph is connected. Since it has $m+n-2$ vertices, it has at least
$m+n-3$ edges. If $t_{13}=0$, this graph can be disconnected, and we find enough ones directly: one for each column
and one for each row if $t_{12}=t_{23}=1$, and a path of $m+n-1$ ones along the lower right boundary of $M$ if
$t_{12}=0$ or $t_{23}=0$.

All steps have the same form. We take a suitable zero of $M$ and ask which entry of $T$ it represents in the copy of
$T$ that appears when it is changed to a one. The position of the zero excludes most of the answers, and each of the
remaining ones gives new ones of $M$ or a copy of $T$ in $M$, which is a contradiction.

Section~\ref{sec:prelim} contains the notation and the facts that hold for all patterns. Sections~\ref{sec:corner} and
\ref{sec:nocorner} contain the proof of Theorem~\ref{thm:main} for $t_{13}=1$ and $t_{13}=0$, and in
Section~\ref{sec:ex} we prove Theorem~\ref{thm:ex}. Section~\ref{sec:large} is about patterns with more than three
rows. Section~\ref{sec:programs} describes two programs that check the statements for small matrices. The proofs do
not use them.

\section{Notation and first facts}\label{sec:prelim}

\subsection{Points and copies}

Transposition of all matrices exchanges upper and lower triangular patterns, and $\sat(m,n,T)=\sat(n,m,T^{\mathsf
t})$. So let $T$ be one of the eight matrices \eqref{eq:T}, and let $m,n\ge3$.

We number the columns of a matrix from left to right and its rows \emph{from bottom to top}. The cell $(x,y)$ is in
column $x$ and row $y$. We identify a matrix with the set $M$ of the cells that contain a one, and call the elements
of $M$ \emph{points}. We use the letters
\[
  \begin{pmatrix}A&B&C\\ &P&E\\ & &Z\end{pmatrix}
\]
for the entries of $T$ on and above the diagonal, and write $B\in T$, $C\in T$, $E\in T$ for $t_{12}=1$, $t_{13}=1$,
$t_{23}=1$. A \emph{copy} of $T$ in a set $M$ of cells is given by three columns $x_1<x_2<x_3$ and three rows
$y_1<y_2<y_3$ such that $M$ contains the cells
\[
  A=(x_1,y_3),\qquad P=(x_2,y_2),\qquad Z=(x_3,y_1),
\]
and the cell $B=(x_2,y_3)$ if $B\in T$, the cell $C=(x_3,y_3)$ if $C\in T$, and the cell $E=(x_3,y_2)$ if $E\in T$,
see Figure~\ref{fig:first}(a). So $M$ is $T$-saturated if and only if it contains no copy of $T$ and for every cell
$z\notin M$ there is a copy of $T$ in $M\cup\{z\}$. This copy contains $z$. If $z$ is its cell $A$, we say that $z$
\emph{plays} $A$, and in the same way for the other letters. A cell can play several letters.

\begin{lemma}\label{lem:roles}
Let $M$ be $T$-saturated, and let $z=(x,y)$ be a cell that is not a point.
\begin{enumerate}
\item[(a)] If $x=1$, then $z$ plays only $A$, and $y\ge3$. If $y=1$, then $z$ plays only $Z$, and $x\ge3$. In
particular $(1,1)$, $(1,2)$ and $(2,1)$ are points.
\item[(b)] If $z$ plays $A$, then there is no point to the left of $z$ in row $y$. If $z$ plays $Z$, then there is no
point below $z$ in column $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A cell of the first column can only be in the first column of a copy, and there is only $A$. It is in the row
$y_3\ge3$. A cell of the lowest row can only be $Z$, and it is in the column $x_3\ge3$.

(b) Suppose that $z$ plays $A$ and that $z'$ is a point to the left of $z$ in its row. If we replace $z$ by $z'$ in
the copy, we get a copy of $T$ in $M$, a contradiction. The proof for $Z$ is the same.
\end{proof}

\subsection{Reflection}

The reflection $(x,y)\mapsto(y,x)$ turns a copy of $T$ into a copy of the pattern with $t_{12}$ and $t_{23}$
exchanged. It exchanges $A$ with $Z$ and $B$ with $E$, and it keeps $P$ and $C$. It also exchanges rows with columns
and the directions left and down. So every statement that we prove for all saturated matrices has a mirror image. In
particular, it is enough to prove Theorem~\ref{thm:main} for one of the two patterns with $t_{12}\ne t_{23}$ and given
$t_{13}$.

\subsection{The upper bound}

Let $M_0$ consist of the rows $1$ and $2$ and the columns $n-1$ and $n$, see Figure~\ref{fig:first}(c). It has
$2m+2n-4$ points. In every copy of $T$ the cell $A$ is in a row $y_3\ge3$ and a column $x_1\le n-2$, so there is no
copy of $T$ in $M_0$. Every cell $(x,y)$ that is not in $M_0$ plays $A$ with $x_2=n-1$, $x_3=n$, $y_2=2$ and $y_1=1$.
Hence $M_0$ is $T$-saturated and $\sat(m,n,T)\le2m+2n-4$. This is the bound \eqref{eq:FKupper} of Fulek and Keszegh.
It remains to show that every $T$-saturated $M$ has at least $2m+2n-4$ points.

\subsection{Leftmost and lowest points}

For a set $M$ of points let $L$ be the set of the points of $M$ that have no point to the left of them in their row,
let $U$ be the set of the points that have no point below them in their column, and let $D=M\setminus(L\cup U)$. So a
point belongs to $D$ if and only if there is a point to the left of it in its row and a point below it in its column.
We shall use this all the time. The points of $D$ lie in the columns $2,\dots,n$ and the rows $2,\dots,m$.

\begin{lemma}\label{lem:LU}
Let $M$ be $T$-saturated, and suppose that $C\in T$ or that both $B\in T$ and $E\in T$. Then every row and every
column contains a point, and $L\cap U=\{(1,1)\}$. Hence $|M|=m+n-1+|D|$.
\end{lemma}

\begin{proof}
If $(1,y)$ is not a point, then it plays $A$ by Lemma~\ref{lem:roles}(a), and the cell $B$ or the cell $C$ of the copy
is a point of row $y$. So every row contains a point, and by reflection every column. Therefore $|L|=m$ and $|U|=n$.
By Lemma~\ref{lem:roles}(a) the point $(1,1)$ exists, and it belongs to $L\cap U$.

Suppose that $z=(x,y)\ne(1,1)$ belongs to $L\cap U$. The leftmost point of row $1$ and the lowest point of column $1$
is $(1,1)$, so $x,y\ge2$. As $z$ is the leftmost point of its row and the lowest point of its column, $(1,y)$ and
$(x,1)$ are not points. Let $B\in T$. The cell $(1,y)$ plays $A$, and the copy has a point $B=(x_2,y)$ in row $y$. So
$x_2\ge x$. If $x_2=x$, then $P$ is a point below $z$ in column $x$, which is impossible. If $x_2>x$, then $z$ can
take the place of $A$, and there is a copy of $T$ in $M$, a contradiction. If $E\in T$, we use the reflection. The
remaining case, $C\in T$ and $B,E\notin T$, will be settled in Lemma~\ref{lem:LUcorner}.
\end{proof}

So for these patterns we have to show that $|D|\ge m+n-3$.

\section{Patterns with a one in the corner}\label{sec:corner}

In this section $C\in T$, that is $t_{13}=1$, and $M$ is a $T$-saturated matrix. Let $\Gamma$ be the bipartite graph
with the $m+n-2$ vertices
\[
  \text{column }2,\ \dots,\ \text{column }n,\quad\text{row }2,\ \dots,\ \text{row }m,
\]
in which column $x$ and row $y$ are joined by an edge if $(x,y)\in D$. We say that two vertices are \emph{linked} if
they belong to the same connected component of $\Gamma$.

\begin{proposition}\label{prop:connected}
If $C\in T$, then $\Gamma$ is connected.
\end{proposition}

A connected graph with $m+n-2$ vertices has at least $m+n-3$ edges. So Proposition~\ref{prop:connected} and
Lemma~\ref{lem:LU} give $|M|\ge2m+2n-4$. We prove the proposition for the pattern with $B,E\in T$, then for the
pattern with $B\in T$ and $E\notin T$, which by reflection settles the one with $B\notin T$ and $E\in T$, too, and
finally for the pattern with $B,E\notin T$. In the schematic pictures a disc is a point of $D$, a circle is a point of
$M$ that may or may not belong to $D$, and a square is the zero that is being considered.

\subsection{The full triangle}

Let $B,C,E\in T$.

\begin{lemma}\label{lem:full}
Every row $y\ge2$ is linked to column $2$ or to a row $y'$ with $2\le y'<y$.
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95]
  \foreach \c/\t in {0/1,1/2,2.4/x_3} {\draw[gray!55] (\c,-0.3) -- (\c,2.3); \node at (\c,-0.6) {\scriptsize$\t$};}
  \foreach \r/\t in {0/y_1,1/y_2,2/y} {\draw[gray!55] (-0.3,\r) -- (2.7,\r); \node at (-0.6,\r) {\scriptsize$\t$};}
  \draw[very thick] (2.4,2) -- (2.4,1);
  \pM{0}{2}\pO{1}{2}\pD{2.4}{2}\pM{1}{1}\pD{2.4}{1}\pM{2.4}{0}
  \node at (1.2,-1.2) {(a)};
  \begin{scope}[xshift=5cm]
    \foreach \c/\t in {0/1,1/2,2.4/x_3} {\draw[gray!55] (\c,-0.3) -- (\c,2.3); \node at (\c,-0.6) {\scriptsize$\t$};}
    \foreach \r/\t in {0/y_1,1/y,2/y_3} {\draw[gray!55] (-0.3,\r) -- (2.7,\r); \node at (-0.6,\r) {\scriptsize$\t$};}
    \draw[very thick] (2.4,1) -- (2.4,2) -- (1,2);
    \pM{0}{2}\pD{1}{2}\pD{2.4}{2}\pM{0}{1}\pO{1}{1}\pD{2.4}{1}\pM{2.4}{0}
    \node at (1.2,-1.2) {(b)};
  \end{scope}
  \begin{scope}[xshift=10cm]
    \foreach \c/\t in {0/1,1/x_2,2.4/x_3} {\draw[gray!55] (\c,-0.3) -- (\c,2.3); \node at (\c,-0.6) {\scriptsize$\t$};}
    \foreach \r/\t in {0/y_1,1/y_2,2/y} {\draw[gray!55] (-0.3,\r) -- (2.7,\r); \node at (-0.6,\r) {\scriptsize$\t$};}
    \draw[very thick] (2.4,2) -- (2.4,1);
    \pO{0}{2}\pM{1}{2}\pD{2.4}{2}\pM{1}{1}\pD{2.4}{1}\pM{2.4}{0}
    \node at (1.2,-1.2) {(c)};
  \end{scope}
\end{tikzpicture}
\caption{The proof of Lemma~\ref{lem:full}: (a) $(2,y)$ plays $B$, (b) $(2,y)$ plays $P$, (c) $(1,y)$ plays $A$. The
thick lines are paths in $\Gamma$.}\label{fig:full}
\end{figure}

\begin{proof}
First let $(1,y)$ and $(2,y)$ be points. Then $(2,y)\in D$, because $(2,1)$ is a point. So row $y$ is joined to column
$2$.

Next let $(1,y)$ be a point and let $(2,y)$ be none. The cells $C$, $E$ and $Z$ of a copy are in a column $x_3\ge3$.
So $(2,y)$ plays $A$, $B$ or $P$, but not $A$ by Lemma~\ref{lem:roles}(b). If it plays $B$, see
Figure~\ref{fig:full}(a), then the copy contains the points $C=(x_3,y)$ and $E=(x_3,y_2)$. They have the points $A$
and $P$ on their left and the point $Z$ below them, so they belong to $D$. Hence the rows $y$ and $y_2$ are both
joined to column $x_3$, and $2\le y_2<y$. If $(2,y)$ plays $P$, see Figure~\ref{fig:full}(b), then the copy contains
the points $B=(2,y_3)$, $C=(x_3,y_3)$ and $E=(x_3,y)$. All three belong to $D$: the point $A$ is to the left of $B$
and $C$, the point $(1,y)$ is to the left of $E$, the point $(2,1)$ is below $B$, and $Z$ is below $C$ and $E$. So row
$y$, column $x_3$, row $y_3$ and column $2$ form a path in $\Gamma$.

Finally, if $(1,y)$ is not a point, then it plays $A$, see Figure~\ref{fig:full}(c). The points $C=(x_3,y)$ and
$E=(x_3,y_2)$ belong to $D$, because $B$ and $P$ are on their left and $Z$ is below them. So the rows $y$ and $y_2$
are both joined to column $x_3$, and $2\le y_2<y$.
\end{proof}

By induction on $y$ all rows are linked to column $2$. This pattern is its own mirror image, so all columns are linked
to row $2$. Hence $\Gamma$ is connected.

\subsection{Two of the three entries}

Let $B,C\in T$ and $E\notin T$. Now a copy consists of the points $A,B,C$ in row $y_3$, the point $P$ below $B$, and
the point $Z$ below $C$, with $Z$ lower than $P$.

\begin{lemma}\label{lem:two}
\begin{enumerate}
\item[(a)] Every column $x\ge2$ such that $(x,1)$ is a point is linked to row $2$.
\item[(b)] Every column $x\ge2$ such that $(x,1)$ is not a point is linked to a column $x'$ with $2\le x'<x$.
\item[(c)] Every row $y\ge2$ contains a point of $D$.
\end{enumerate}
\end{lemma}

By (a) and (b) all columns are linked to row $2$, and by (c) every row is joined to some column. So $\Gamma$ is
connected.

\begin{proof}[Proof of (a)]
We use induction, beginning with the largest $x$. If $(x,2)$ is a point, it belongs to $D$ because of $(1,2)$ and
$(x,1)$, and column $x$ is joined to row $2$. Otherwise $(x,2)$ plays $P$ or $Z$, because the other cells are in a row
$y_3\ge3$, but not $Z$ by Lemma~\ref{lem:roles}(b). So it plays $P$, and the copy contains the points $B=(x,y_3)$,
$C=(x_3,y_3)$ and $Z=(x_3,1)$. Then $B$ and $C$ belong to $D$, so the columns $x$ and $x_3$ are both joined to row
$y_3$. Since $x_3>x$ and $(x_3,1)$ is a point, column $x_3$ is linked to row $2$ by the induction hypothesis.
\end{proof}

\begin{proof}[Proof of (b)]
We consider the triples $(x_2,y_2,y_3)$ with $x_2<x$ and $1<y_2<y_3$ such that $(x_2,y_2)$, $(x_2,y_3)$ and $(x,y_3)$
are points and row $y_3$ contains a point to the left of $(x_2,y_3)$. If a cell $(x,v)\notin M$ plays $Z$, then the
copy gives such a triple with $y_2>v$. In particular there is at least one triple, because $(x,1)$ plays $Z$ by
Lemma~\ref{lem:roles}(a).

Let $h$ be the row of the lowest point of column $x$. Suppose that there is a triple with $y_3>h$. Then $(x_2,y_3)$
and $(x,y_3)$ belong to $D$, so the columns $x_2$ and $x$ are both joined to row $y_3$, and (b) holds with $x'=x_2$.

Now suppose that $y_3=h$ for all triples. Take one with the largest $y_2$, and let $(w,h)$ be a point to the left of
$(x_2,h)$. The cell $(x,y_2)$ is not a point, because $y_2<h$. It does not play $A$ by Lemma~\ref{lem:roles}(b),
because $(x_2,y_2)$ is on its left. It does not play $B$ or $C$, because then $P$ or $Z$ would be a point below it in
column $x$. It does not play $Z$ by the choice of the triple. So it plays $P$. Let $A',B',C',Z'$ be the other points
of the copy, with $B'=(x,y')$. Then $y'\ge h$, and $Z'$ is lower than row $y_2$ and to the right of column $x$. If
$y'=h$, then $(w,h)$, $(x_2,h)$, $C'$, $(x_2,y_2)$, $Z'$ form a copy of $T$ in $M$, see Figure~\ref{fig:two}(a). If
$y'>h$, then $A'$, $B'$, $C'$, $(x,h)$, $Z'$ form a copy of $T$ in $M$, see Figure~\ref{fig:two}(b). Both are
impossible.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.85]
  \foreach \c/\t in {0/w,1/x_2,2/x,3.3/{}} {\draw[gray!55] (\c,-0.3) -- (\c,2.4); \node at (\c,-0.6) {\scriptsize$\t$};}
  \foreach \r/\t in {0/{},1/y_2,2/h} {\draw[gray!55] (-0.3,\r) -- (3.6,\r); \node at (-0.6,\r) {\scriptsize$\t$};}
  \draw[very thick] (0,2) -- (3.3,2) -- (3.3,0) (1,2) -- (1,1);
  \pM{0}{2}\pM{1}{2}\pM{2}{2}\pM{3.3}{2}\pM{1}{1}\pO{2}{1}\pM{3.3}{0}
  \node at (3.65,2.3) {\scriptsize$C'$}; \node at (3.65,0.25) {\scriptsize$Z'$}; \node at (2.25,2.3) {\scriptsize$B'$};
  \node at (1.6,-1.2) {(a)};
  \begin{scope}[xshift=7.5cm]
    \foreach \c/\t in {0/{},1/x_2,2/x,3.3/{}} {\draw[gray!55] (\c,-0.3) -- (\c,3.2); \node at (\c,-0.6) {\scriptsize$\t$};}
    \foreach \r/\t in {0/{},1/y_2,2/h,2.8/y'} {\draw[gray!55] (-0.3,\r) -- (3.6,\r); \node at (-0.6,\r) {\scriptsize$\t$};}
    \draw[very thick] (0,2.8) -- (3.3,2.8) -- (3.3,0) (2,2.8) -- (2,2);
    \pM{0}{2.8}\pM{2}{2.8}\pM{3.3}{2.8}\pM{2}{2}\pM{1}{2}\pM{1}{1}\pO{2}{1}\pM{3.3}{0}
    \node at (0.3,3.1) {\scriptsize$A'$}; \node at (2.25,3.1) {\scriptsize$B'$}; \node at (3.65,3.1) {\scriptsize$C'$}; \node at (3.65,0.25) {\scriptsize$Z'$};
    \node at (1.6,-1.2) {(b)};
  \end{scope}
\end{tikzpicture}
\caption{The end of the proof of Lemma~\ref{lem:two}(b). The thick lines show the copy of $T$ in $M$.}\label{fig:two}
\end{figure}

\begin{proof}[Proof of (c)]
Suppose that row $y\ge2$ contains no point of $D$. If $(1,y)$ is not a point, then it plays $A$, and the point $C$ of
the copy belongs to $D$, because $B$ is on its left and $Z$ is below it. So $(1,y)$ is a point, and no other point of
row $y$ has a point below it. This also shows that a cell of row $y$ to the right of $(1,y)$ never plays $B$, because
then $C$ would be a point of row $y$ with $Z$ below it.

Let $W$ be the set of the columns $x\ge2$ that contain a point below row $y$ and a point above row $y$. The cell
$(2,y)$ is not a point, because $(2,1)$ is one. It is in the column $x_1$ or $x_2$ of its copy. It does not play $A$
by Lemma~\ref{lem:roles}(b), and not $B$. So it plays $P$, and the points $C$ and $Z$ of the copy show that $x_3\in
W$. Let $x$ be the largest element of $W$. Then $(x,y)$ is not a point, because a point of column $x$ is below it. It
does not play $A$ or $Z$ by Lemma~\ref{lem:roles}(b), and not $B$. It does not play $C$, because then $B$ would be a
point of row $y$ with $A$ on its left and $P$ below it, that is a point of $D$. So it plays $P$, and the column
$x_3>x$ of the copy belongs to $W$, a contradiction.
\end{proof}

\subsection{Only the corner}\label{sec:onlycorner}

Let $C\in T$ and $B,E\notin T$. Now a copy consists of the points $A=(x_1,y_3)$, $C=(x_3,y_3)$, $Z=(x_3,y_1)$ and a
point $P$ strictly inside the rectangle that they span. By the first part of Lemma~\ref{lem:LU}, whose proof is
complete for this pattern, every row $y$ has a leftmost point, in column $l(y)$ say, and every column $x$ has a lowest
point, in row $h(x)$ say. For a point $d=(x,y)$ in $D$ let
\[
  R(d)=\{(u,v):\ l(y)<u<x,\ h(x)<v<y\},
\]
see Figure~\ref{fig:corner}(a). Then the following holds.
\begin{align}
  &\text{For $d\in D$ the rectangle $R(d)$ contains no point of $M$.}\label{eq:R1}\\
  &\text{A cell $z\notin M$ plays $P$ if and only if $z\in R(d)$ for some $d\in D$.}\label{eq:R2}
\end{align}
Indeed, the points $(l(y),y)$, $d$, $(x,h(x))$ and a point in $R(d)$ would form a copy of $T$ in $M$. If $z$ plays
$P$, then the point $C$ of the copy belongs to $D$, and $z\in R(C)$. The converse is clear.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.9]
  \fill[gray!20] (0,0) rectangle (3,2);
  \draw[gray!70] (0,0) rectangle (3,2);
  \pM{0}{2}\pD{3}{2}\pM{3}{0}
  \node at (3.3,2.25) {\scriptsize$d$}; \node at (1.5,1) {\scriptsize$R(d)$};
  \node at (0,-0.4) {\scriptsize$l(y)$}; \node at (3,-0.4) {\scriptsize$x$}; \node at (-0.5,2) {\scriptsize$y$}; \node at (-0.55,0) {\scriptsize$h(x)$};
  \node at (1.5,-1.1) {(a)};
  \begin{scope}[xshift=6cm]
    \draw[gray!70,fill=gray!20] (0,0) rectangle (3.2,2.7);
    \draw[gray!70,fill=gray!40,fill opacity=0.5] (2,0.5) rectangle (4.4,2.2);
    \pM{0}{2.7}\pD{3.2}{2.7}\pM{3.2}{0}\pM{2}{2.2}\pD{4.4}{2.2}\pM{4.4}{0.5}
    \draw[gray!55] (-0.3,1.3) -- (5.3,1.3);
    \pO{1.1}{1.3}\pO{3.2}{1.3}\pM{5}{1.3}
    \node at (-0.6,1.3) {\scriptsize$Y$}; \node at (3.5,2.95) {\scriptsize$d'$}; \node at (4.75,2.4) {\scriptsize$d''$};
    \node at (1.1,-0.4) {\scriptsize$p$}; \node at (3.2,-0.4) {\scriptsize$X'$}; \node at (4.4,-0.4) {\scriptsize$X''$}; \node at (5,-0.4) {\scriptsize$x$};
    \node at (0,-0.4) {\scriptsize$l(Y')$}; \node at (2,-0.4) {\scriptsize$l(Y'')$};
    \node at (2.5,-1.1) {(b)};
  \end{scope}
\end{tikzpicture}
\caption{(a) The rectangle $R(d)$ contains no points. (b) The end of the proof of Lemma~\ref{lem:corner}(b): here the
leftmost point of row $Y''$ lies in $R(d')$.}\label{fig:corner}
\end{figure}

\begin{lemma}\label{lem:LUcorner}
$L\cap U=\{(1,1)\}$.
\end{lemma}

\begin{proof}
Suppose that $z=(x,y)\ne(1,1)$ belongs to $L\cap U$. As in the proof of Lemma~\ref{lem:LU} we have $x,y\ge2$. Moreover
$l(y)=x$ and $h(x)=y$. Let $V$ be the set of all triples $(u,v,Y)$ such that $(x,Y)$ and $(u,v)$ are points and
\[
  Y>y,\qquad l(Y)<u<x,\qquad 1<v<y.
\]
We claim: if a cell $(x,v_0)$ with $v_0<y$ plays $Z$, then there is a triple $(u,v,Y)\in V$ with $v>v_0$. Let
$C=(x,Y)$ and $P=(u,v)$ be the points of the copy. Then $l(Y)<u<x$ and $v_0<v<Y$. Since $z$ is the lowest point of
column $x$, we have $Y\ge y$, and $Y\ne y$, because $A$ is to the left of $C$, but no point is to the left of $z$. So
$C\in D$ and $h(x)=y<Y$. By \eqref{eq:R1} the point $P$ is not in $R(C)$, hence $v\le y$. And $v\ne y$, because no
point is to the left of $z$. This proves the claim.

The cell $(x,1)$ is not a point, because $y\ge2$, and it plays $Z$. So $V$ is not empty. Choose $(u,v,Y)\in V$ with
the largest $v$. The cell $(x,v)$ is not a point, because $v<y$. It does not play $A$ by Lemma~\ref{lem:roles}(b),
because $(u,v)$ is on its left. It does not play $C$, because there is no point below it. It does not play $Z$ by the
claim and the choice of $v$. So it plays $P$, and by \eqref{eq:R2} there is a point $d=(X,Y')$ in $D$ with $l(Y')<x<X$
and $h(X)<v<Y'$. The point $z=(x,y)$ is not in $R(d)$, therefore $Y'\le y$. And $Y'\ne y$, because $l(y)=x$. So
$v<Y'<y$. If $l(Y')>l(Y)$, then $(l(Y'),Y',Y)$ belongs to $V$, in contradiction to the choice of $v$. So $l(Y')\le
l(Y)<u$, and $(u,v)$ lies in $R(d)$, in contradiction to \eqref{eq:R1}.
\end{proof}

This completes the proof of Lemma~\ref{lem:LU}.

\begin{lemma}\label{lem:corner}
\begin{enumerate}
\item[(a)] Every column $x\ge2$ such that $(x,1)$ is a point is linked to row $2$.
\item[(b)] Every column $x\ge2$ such that $(x,1)$ is not a point is linked to a column $x'$ with $2\le x'<x$.
\end{enumerate}
\end{lemma}

So all columns are linked to row $2$. This pattern is its own mirror image, so all rows are linked to column $2$, and
$\Gamma$ is connected. This will complete the proof of Proposition~\ref{prop:connected}.

\begin{proof}[Proof of (a)]
We use induction, beginning with the largest $x$. If $(x,2)$ is a point, it belongs to $D$ because of $(1,2)$ and
$(x,1)$, and column $x$ is joined to row $2$. Otherwise it plays neither $A$ nor $Z$ by Lemma~\ref{lem:roles}(b), and
not $C$, which is in a row $y_3\ge3$. So it plays $P$, and by \eqref{eq:R2} there is a point $d=(X,Y)\in D$ with
$l(Y)<x<X$ and $h(X)=1$. Among all points $d=(X,Y)\in D$ with these two properties we choose one with the largest $Y$.
If $(x,Y)$ is a point, it belongs to $D$, because $(l(Y),Y)$ is on its left and $(x,1)$ is below it. Then the columns
$x$ and $X$ are both joined to row $Y$, and column $X$ is linked to row $2$ by the induction hypothesis.

Suppose that $(x,Y)$ is not a point. It plays neither $A$ nor $Z$ by Lemma~\ref{lem:roles}(b). If it plays $C$, then
the point $P=(u,v)$ of the copy satisfies $l(Y)<u<x<X$ and $1<v<Y$, so it lies in $R(d)$, in contradiction to
\eqref{eq:R1}. So it plays $P$, and there is a point $d'=(X',Y')\in D$ with $l(Y')<x<X'$ and $h(X')<Y<Y'$. By the
choice of $Y$ we have $h(X')\ge2$, in particular $X'\ne X$. The point $d=(X,Y)$ does not lie in $R(d')$, so $X>X'$.
Now $l(Y)<x<X'<X$ and $1<h(X')<Y$, so the lowest point of column $X'$ lies in $R(d)$, in contradiction to
\eqref{eq:R1}.
\end{proof}

\begin{proof}[Proof of (b)]
Let $S$ be the set of all triples $(p,q,Y)$ such that $(x,Y)$ and $(p,q)$ are points and
\[
  l(Y)<p<x,\qquad 1<q<Y.
\]
If a cell $(x,v)\notin M$ plays $Z$, then the points $P=(p,q)$ and $C=(x,Y)$ of the copy give a triple in $S$ with
$q>v$. In particular $S$ is not empty, because $(x,1)$ plays $Z$ by Lemma~\ref{lem:roles}(a).

\emph{Step 1. There is a triple in $S$ with $Y>h(x)$.} Let $h=h(x)$, and suppose that $Y=h$ for all triples in $S$.
Choose one, $(p,q,h)$, with the largest $q$. The cell $(x,q)$ is not a point, because $q<h$. It does not play $A$,
because $(p,q)$ is on its left, it does not play $C$, because no point is below it, and it does not play $Z$ by the
choice of $q$. So there is a point $d=(X,Y')\in D$ with $l(Y')<x<X$ and $h(X)<q<Y'$. The point $(x,h)$ does not lie in
$R(d)$, so $Y'\le h$. If $l(Y')\le l(h)$, then $l(Y')<p$, and $(p,q)$ lies in $R(d)$, in contradiction to
\eqref{eq:R1}. If $l(Y')>l(h)$, then $Y'<h$, and $(l(Y'),Y',h)$ is a triple in $S$ with $Y'>q$, in contradiction to
the choice of $q$.

\emph{Step 2.} Now let $Y$ be the largest row that occurs in the triples of $S$, and among the triples with this $Y$
choose $(p,q,Y)$ with the smallest $p$. Then $Y>h(x)$ by Step 1, so $(x,Y)$ belongs to $D$, and column $x$ is joined
to row $Y$. We look for another point of $D$ in row $Y$, to the left of $(x,Y)$. The choice of the triple has two
consequences:
\begin{align}
  &\text{if $(x,Y')$ is a point and $Y'>Y$, then $l(Y')\ge p$;}\label{eq:S1}\\
  &\text{if $(X,Y)\notin M$ plays $C$ and $X<x$, then the point $P=(s,t)$ of the copy has $s\ge p$.}\label{eq:S2}
\end{align}
For otherwise $(p,q,Y')$ would be a triple in $S$ with a larger $Y$, or $(s,t,Y)$ one with a smaller $p$.

If $(p,Y)$ is a point, it belongs to $D$, because $(l(Y),Y)$ is on its left and $(p,q)$ is below it, and we are done.
Otherwise it does not play $A$ or $Z$ by Lemma~\ref{lem:roles}(b), and not $C$ by \eqref{eq:S2}. So it plays $P$ and
lies in $R(d')$ for some $d'=(X',Y')\in D$. Choose such a point $d'$ with the largest $X'$. Then $l(Y')<p<X'$ and
$h(X')<Y<Y'$. The point $(x,Y)$ does not lie in $R(d')$, so $X'\le x$, and $X'\ne x$ by \eqref{eq:S1}. So $p<X'<x$.

If $(X',Y)$ is a point, it belongs to $D$, because $(l(Y),Y)$ is on its left and $(X',h(X'))$ is below it, and we are
done. Suppose that it is not a point. For the same reason it plays neither $A$ nor $Z$. If it plays $C$, then the
point $P=(s,t)$ of the copy satisfies $p\le s<X'$ by \eqref{eq:S2} and $h(X')<t<Y$, because $Z$ is a point of column
$X'$. So $(s,t)$ lies in $R(d')$, in contradiction to \eqref{eq:R1}. Hence $(X',Y)$ plays $P$ and lies in $R(d'')$ for
some $d''=(X'',Y'')\in D$. So $l(Y'')<X'<X''$ and $h(X'')<Y<Y''$. If $l(Y'')<p$, then $(p,Y)$ lies in $R(d'')$, in
contradiction to the choice of $X'$. So
\[
  l(Y')<p\le l(Y'')<X'<X'',
\]
see Figure~\ref{fig:corner}(b). The point $d'=(X',Y')$ does not lie in $R(d'')$, so $Y'\ge Y''$. The point
$(l(Y''),Y'')$ does not lie in $R(d')$, so $Y''\ge Y'$. So $Y'=Y''$, in contradiction to $l(Y')<l(Y'')$.
\end{proof}

\section{Patterns with a zero in the corner}\label{sec:nocorner}

In this section $C\notin T$, that is $t_{13}=0$, and $M$ is a $T$-saturated matrix. In a copy of $T$ the cells in
column $x_3$ are now $Z$ and, if $E\in T$, the cell $E$. They are below row $y_3$. So a cell of the last column that
is not a point is in one of the rows $1,\dots,m-1$, and in one of the rows $1,\dots,m-2$ if $E\notin T$. This shows:
\begin{equation}\label{eq:corner}
  (n,m)\text{ is a point, and if }E\notin T\text{, then }(n,m-1)\text{ is a point, too.}
\end{equation}

\subsection{Both neighbors}

Let $B,E\in T$ and $C\notin T$. We have $|M|=m+n-1+|D|$ by Lemma~\ref{lem:LU}, and we shall find one point of $D$ in
every column $x\ge2$ and one in every row $y\ge2$ such that almost all of these points are different.

\begin{lemma}\label{lem:above}
(a) If $(x,y)\in L$, then all points above $(x,y)$ in column $x$ belong to $L$. (b) If $(x,y)\in U$, then all points
to the right of $(x,y)$ in row $y$ belong to $U$.
\end{lemma}

\begin{proof}
By reflection it is enough to prove (a). Suppose that $(x,Y)$ is a point with $Y>y$ and that there is a point $(w,Y)$
with $w<x$. Then $x\ge2$, and $(1,y)$ is not a point, because $(x,y)\in L$. So $(1,y)$ plays $A$. The copy has the
points $B=(x_2,y)$, $P=(x_2,y_2)$, $E$ and $Z$, and $x_2\ge x$. If $x_2>x$, then $(x,y)$ can take the place of $A$. If
$x_2=x$, then $(w,Y)$, $(x,Y)$, $P$, $E$, $Z$ form a copy of $T$. Both are impossible.
\end{proof}

Every column $x\ge2$ contains a point that is not in $L$. Otherwise $(x,1)$ would not be a point, because $(1,1)$ is
on its left, so it would play $Z$, and the point $E$ of the copy is a point of column $x$ with $P$ on its left. By
reflection every row $y\ge2$ contains a point that is not in $U$. So we can define
\begin{center}
$f_x$ is the highest point of column $x$ that is not in $L$ \quad$(2\le x\le n)$,\\
$e_y$ is the rightmost point of row $y$ that is not in $U$ \quad$(2\le y\le m)$.
\end{center}

\begin{lemma}\label{lem:fe}
All points $f_x$ and $e_y$ belong to $D$.
\end{lemma}

\begin{proof}
By reflection it is enough to show that $f_x=(x,F)$ is not in $U$. Suppose that it is, so there is no point below it
in column $x$. By Lemma~\ref{lem:above}(b) we have:
\begin{equation}\label{eq:right}
  \text{no point to the right of $f_x$ in row $F$ has a point below it.}
\end{equation}

\emph{There is no other point in column $x$.} Otherwise let $(x,y)$ be the lowest point above $f_x$. It is in $L$, so
$(1,y)$ is not a point and plays $A$. The copy has a point $B=(x_2,y)$ with $x_2\ge x$. If $x_2>x$, then $(x,y)$ can
take the place of $A$, a contradiction. If $x_2=x$, then $P$ is a point of column $x$ below $(x,y)$, so $P=f_x$. Then
$E$ is a point to the right of $f_x$ with $Z$ below it, in contradiction to \eqref{eq:right}.

We call a row $Y>F$ \emph{good} if it contains a point that is not in $L$ in a column to the left of $x$.

\emph{There is a good row.} If $F>1$, then $(x,1)$ is not a point and plays $Z$. The point $E$ of the copy is in
column $x$, so $E=f_x$. The row $y_3>F$ of the copy is good, because it contains $B$ with $A$ on its left. If $F=1$,
then $(x,2)$ is not a point. It does not play $A$ or $B$, which are in a row $y_3\ge3$, and it does not play $P$ or
$Z$, because then $B$ or $E$ would be a point above it in column $x$. So it plays $E$, and again the row $y_3$ of the
copy is good.

\emph{Above every good row there is another one.} Let $Y$ be good. The cell $(x,Y)$ is not a point. It does not play
$A$ by Lemma~\ref{lem:roles}(b). It does not play $P$ or $Z$, because no point is above it in column $x$. If it plays
$B$, then $P=f_x$, and $E$ is a point to the right of $f_x$ with $Z$ below it, in contradiction to \eqref{eq:right}.
So it plays $E$, and the row $y_3>Y$ of the copy is good, because it contains $B$ with $A$ on its left.

The last two statements contradict each other, because there are only finitely many rows.
\end{proof}

\begin{lemma}\label{lem:feequal}
If $f_x=e_y$, then this point is $(n,m)$.
\end{lemma}

\begin{proof}
Let $d=(x,y)$ be the point $f_x=e_y$. By Lemma~\ref{lem:fe} it belongs to $D$. Let $(w,y)$ be a point to the left of
it. We first note:
\begin{equation}\label{eq:noPEZ}
  \text{there are no points $(x,y_2)$, $(x_3,y_2)$, $(x_3,y_1)$ with $x<x_3$ and $y_1<y_2\le y$.}
\end{equation}
For if $y_2=y$, then $(x_3,y)$ would be a point to the right of $e_y$ that is not in $U$. If $y_2<y$, then $(w,y)$,
$d$ and the three points form a copy of $T$.

\emph{There is no point above $d$ in column $x$, and no point to the right of $d$ in row $y$.} Suppose that there is a
point above $d$, and let $(x,Y)$ be the lowest one. It is in $L$, because $d=f_x$. So $(1,Y)$ is not a point and plays
$A$. The copy has a point $B=(x_2,Y)$ with $x_2\ge x$. If $x_2>x$, then $(x,Y)$ can take the place of $A$. So $x_2=x$,
and $P$ is a point of column $x$ below $(x,Y)$. So $P$ is in a row $y_2\le y$, and $P,E,Z$ contradict
\eqref{eq:noPEZ}. The second statement is the reflection of the first one.

If $y=m$, then $x=n$, because $(n,m)$ is a point, and in the same way $x=n$ implies $y=m$. Suppose that $x<n$ and
$y<m$. Let $Y>y$. The cell $(x,Y)$ is not a point. It does not play $P$ or $Z$, because then $B$ or $E$ would be a
point above it in column $x$. It does not play $B$, because then $P$ would be a point of column $x$ below it, so in a
row $y_2\le y$, and $P,E,Z$ would contradict \eqref{eq:noPEZ}. So it plays $A$ or $E$.

Suppose that some row above $y$ contains a point that is not in $L$ in a column to the left of $x$, and let $Y$ be the
highest row of this kind. Then $(x,Y)$ does not play $A$ by Lemma~\ref{lem:roles}(b). So it plays $E$, and then the
row $y_3>Y$ of the copy is of this kind because of the point $B$, a contradiction. Hence there is no such row, and
therefore no cell $(x,Y)$ with $Y>y$ plays $E$. So all of them play $A$, and by Lemma~\ref{lem:roles}(b) the rows
above $y$ contain no points in the columns $1,\dots,x$. By reflection the columns to the right of $x$ contain no
points in the rows $1,\dots,y$. But $(x,y+1)$ plays $A$, and the point $P=(x_2,y_2)$ of the copy satisfies $x_2>x$ and
$y_2\le y$, a contradiction.
\end{proof}

By Lemmas~\ref{lem:fe} and \ref{lem:feequal} the set $D$ contains at least $(n-1)+(m-1)-1=m+n-3$ points. So
$|M|\ge2m+2n-4$. Figure~\ref{fig:nocorner}(a) shows an example.

\subsection{The lower right boundary}

Now let $C\notin T$ and $E\notin T$. The pattern with $E\in T$ and $B,C\notin T$ is the mirror image of the one with
$B\in T$ and $C,E\notin T$. We say that a cell $(x',y')$ is \emph{southeast} of $(x,y)$ if $x'>x$ and $y'<y$. Let $S$
be the set of the points of $M$ that have no point southeast of them.

\begin{lemma}[Fulek and Keszegh {\cite[Lemma 3.3]{FK}}]\label{lem:path}
If $C,E\notin T$, then $S$ is a path from $(1,1)$ to $(n,m)$ with steps $(1,0)$ and $(0,1)$. In particular
$|S|=m+n-1$.
\end{lemma}

\begin{proof}
The lemma in \cite{FK} is more general. Here is the proof for our patterns. The points $(1,1)$ and $(n,m)$ belong to
$S$. If $(x,y)$ and $(x',y')$ are points of $S$, then neither is southeast of the other. So $x\le x'$ and $y\le y'$ or
the other way round. This means that $S$ is a chain for the coordinatewise order, with the least element $(1,1)$ and
the greatest element $(n,m)$. Let $p=(x,y)$ and $q=(x',y')$ be two consecutive elements of this chain, $p$ before $q$,
and suppose that $q-p$ is neither $(1,0)$ nor $(0,1)$. If $x<x'$ and $y<y'$, let $c=(x',y)$. Otherwise $p$ and $q$ are
in the same row or in the same column, and we choose a cell $c$ strictly between them. A cell southeast of $c$ is also
southeast of $p$ or of $q$, so no point is southeast of $c$. Hence $c$ is not a point, because otherwise it would
belong to $S$ and lie between $p$ and $q$. It does not play $A$, $B$ or $P$, because $Z$ is southeast of these. So it
plays $Z$. Let $P=(x_2,y_2)$ be the point of the copy, which is northwest of $c$. No point is southeast of $P$,
because it could take the place of $Z$. So $P\in S$. If $p$ and $q$ are in one row, then $q$ is southeast of $P$, and
if they are in one column, then $p$ is southeast of $P$. This is impossible. If $c=(x',y)$, then $x_2<x'$ and $y_2>y$.
So $P$ comes before $q$ and after $p$ in the chain, which is impossible, too.
\end{proof}

\begin{lemma}\label{lem:pathB}
Let $B\in T$ and $C,E\notin T$.
\begin{enumerate}
\item[(a)] $L\cap S=\{(1,1)\}$.
\item[(b)] If $p=(x,y)$ is a point of $S$ different from $(1,1)$ and $(n,m)$, then there is a point above $p$ in
column $x$ that is not in $L$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $(x,y)\in L\cap S$. If $x=1$, then $y=1$, because otherwise $(2,1)$ is southeast of $(x,y)$. If $x\ge2$, then
$(1,y)$ is not a point and plays $A$. The copy has a point $B=(x_2,y)$, so $x_2\ge x$, and its point $Z$ is southeast
of $(x,y)$, a contradiction.

(b) By (a) we have $x\ge2$. If the next point of the path $S$ is $(x,y+1)$, then this point is not in $L$ by (a).
Otherwise the next point is $(x+1,y)$. Then $x<n$, and $y<m$, because $(n,m-1)$ is a point by \eqref{eq:corner} and is
not southeast of $p$. Suppose that all points above $p$ in column $x$ belong to $L$, and consider the cell
$c=(x,y+1)$.

Let $c$ be a point. It is in $L$, so $(1,y+1)$ is not a point and plays $A$. The copy has points $B=(x_2,y+1)$ with
$x_2\ge x$, $P=(x_2,y_2)$ with $y_2\le y$ and $Z$ southeast of $P$. So $Z$ is southeast of $p$, a contradiction.

Let $c$ not be a point. If it plays $A$ or $B$, then the point $P$ of the copy is in a column $x_2\ge x$ and a row
$y_2\le y$, and $Z$ is southeast of $p$ again. If it plays $P$, then $B$ is a point above $p$ with $A$ on its left, in
contradiction to our assumption. If it plays $Z$, then $A$, $B$, $P$ and $p$ form a copy of $T$ in $M$, because $p$ is
below $c$. All of this is impossible.
\end{proof}

Now we can count the points of $M$ for the pattern with $B\in T$ and $C,E\notin T$. Every row $y$ contains a point,
because $(1,y)$ is a point or plays $A$ with a point $B$ in row $y$. So $|L|=m$. Every column $x\ge2$ contains a point
of the path $S$, which is not in $L$ by Lemma~\ref{lem:pathB}(a). Let $f_x$ be the highest point of column $x$ that is
not in $L$. By Lemma~\ref{lem:pathB}(b) no point of $S\setminus\{(1,1),(n,m)\}$ is one of the $f_x$, and by (a) none
is in $L$. So $L$, the set of the points $f_2,\dots,f_n$, and $S\setminus\{(1,1),(n,m)\}$ are disjoint, see
Figure~\ref{fig:nocorner}(b), and
\[
  |M|\ge m+(n-1)+(m+n-3)=2m+2n-4 .
\]

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.62]
  \board{5}{5}
  \foreach \c/\r/\name in {1/1/LU,2/1/U,1/2/L,2/2/e,3/2/U,1/3/L,2/3/f,3/3/e,4/3/U,2/4/L,3/4/f,4/4/e,5/4/U,1/5/L,4/5/f,5/5/fe} {\cellname{\c}{\r}{\name}}
  \node at (2.5,-0.9) {(a)};
  \begin{scope}[xshift=9cm]
    \draw[gray!35,line width=8pt] (0.5,0.5) -- (2.5,0.5) -- (2.5,1.5) -- (3.5,1.5) -- (3.5,2.5) -- (4.5,2.5) -- (4.5,3.5) -- (5.5,3.5) -- (5.5,4.5);
    \board{6}{5}
    \foreach \c/\r/\name in {1/1/L,2/1/S,3/1/S,1/2/L,2/2/f,3/2/S,4/2/S,1/3/L,3/3/f,4/3/S,5/3/S,3/4/L,4/4/f,5/4/S,6/4/S,2/5/L,5/5/f,6/5/f} {\cellname{\c}{\r}{\name}}
    \node at (3,-0.9) {(b)};
  \end{scope}
\end{tikzpicture}
\caption{Two saturated matrices with the points that are counted in this section. Empty cells contain zeros. (a) For
the pattern with $B,E\in T$: the points of $L$ and $U$, the points $f_x$ ($f$) and the points $e_y$ ($e$). (b) For the
pattern with only $B\in T$: the points of $L$, the points $f_x$, and the other points of the gray path
$S$.}\label{fig:nocorner}
\end{figure}

\subsection{The identity matrix}

For $T=I_3$ Theorem~\ref{thm:main} is the case $k=3$ of \eqref{eq:BC}. We include a short proof. Let $N$ be the set of
the points of $M$ that have no point northwest of them, that is above and to the left. The half turn
$(x,y)\mapsto(n+1-x,m+1-y)$ maps copies of $I_3$ to copies of $I_3$ and exchanges southeast and northwest. So
Lemma~\ref{lem:path} gives $|S|=|N|=m+n-1$. Let $p=(x,y)$ be in $S\cap N$. If $x\ge2$ and $y\le m-1$, then the cell
$c=(x-1,y+1)$ is not a point, because it is northwest of $p$. If it plays $P$ or $Z$, then $A$ is a point northwest of
$c$ and of $p$. If it plays $A$, then the point $P$ of the copy is in a column $x_2\ge x$ and a row $y_2\le y$, so $Z$
is southeast of $p$. Both are impossible. So $x=1$ or $y=m$, and by the half turn $x=n$ or $y=1$. Hence $p$ is $(1,1)$
or $(n,m)$, and $|M|\ge|S\cup N|=2(m+n-1)-2=2m+2n-4$. This completes the proof of Theorem~\ref{thm:main}.

\section{Matrices with many ones}\label{sec:ex}

\begin{proof}[Proof of Theorem~\ref{thm:ex}]
By Theorem~\ref{thm:main} it is enough to show that a matrix $M$ that avoids $T$ has at most $2m+2n-4$ points if
$t_{13}=0$ or $m=3$ or $n=3$, and to give an example with more points if $t_{13}=1$ and $m,n\ge4$.

First let $m=3$. If $M$ has more than $2n+2$ points, then it has at least three full columns, and these contain every
pattern with three rows and three columns. So $|M|\le2n+2=2m+2n-4$. The case $n=3$ is the same.

Now let $t_{13}=0$. If $M$ avoids $T$, then it avoids the pattern with $t_{12}=t_{23}=1$ and $t_{13}=0$. So let $T$ be
this pattern. Let $L$, $U$ and $D$ be defined as in Section~\ref{sec:prelim}. If every row and every column contains a
point, then the leftmost point of row $1$ belongs to $L\cap U$, and $|L\cup U|\le m+n-1$. If a row or a column
contains no point, then $|L|+|U|\le m+n-1$. Consider a point $p$ of $D$. There cannot be a point $q\in D$ above $p$ in
its column and at the same time a point $r\in D$ to the right of $p$ in its row, because a point to the left of $q$,
the points $q$, $p$, $r$ and a point below $r$ would form a copy of $T$. So every point of $D$ is the highest point of
$D$ in its column or the rightmost point of $D$ in its row. The points of $D$ lie in $n-1$ columns and $m-1$ rows, and
the rightmost point in the highest row that contains points of $D$ is counted twice. So $|D|\le(n-1)+(m-1)-1$, also if
$D$ is empty, and $|M|\le2m+2n-4$.

Finally let $t_{13}=1$. The matrix
\begin{equation}\label{eq:thirteen}
  \begin{pmatrix}0&1&1&1\\1&1&0&1\\1&1&1&1\\1&1&1&0\end{pmatrix}
\end{equation}
has $13=2\cdot4+2\cdot4-3$ ones. It avoids the pattern with $t_{13}=1$ and $t_{12}=t_{23}=0$, because the rectangles
$R(d)$ of Section~\ref{sec:onlycorner} contain no points: the only one that is not empty belongs to $d=(4,4)$ and
consists of the cell $(3,3)$. So it avoids all patterns with $t_{13}=1$. To a matrix that avoids the pattern with
$t_{13}=1$ and $t_{12}=t_{23}=0$ we can add a new row at the top that has ones only in the last two columns, and a new
column at the left that has ones only in the two lowest rows. A copy that uses the new row would have $A$ and $C$ in
this row and a column between them. A copy that uses the new column would have $A$ in it, in a row $y_3\ge3$. So the
larger matrices avoid the pattern, too, and every new row or column has two ones. In this way we get from
\eqref{eq:thirteen} an $m\times n$ matrix with $2m+2n-3$ ones for all $m,n\ge4$.
\end{proof}

The matrix \eqref{eq:thirteen} is in fact saturated for all four patterns with $t_{13}=1$. We do not know the function
$\ex(m,n,T)$ for these patterns. For $t_{12}=t_{13}=t_{23}=1$ it grows faster than linearly, because $T$ contains the
$2\times2$ matrix of ones.

\section{Larger triangular patterns}\label{sec:large}

For a matrix $P'$ let $P'\oplus1$ be the matrix $\begin{pmatrix}P'&0\\0&1\end{pmatrix}$.

\begin{theorem}[Fulek and Keszegh {\cite[Theorem 1.9]{FK}}]\label{thm:FK}
Let $P'=A\oplus1$ for some 0-1 matrix $A$. Then
\begin{equation}\label{eq:FK}
  \sat(m,n,P'\oplus1)=\sat(m-1,n-1,P')+m+n-1\qquad(m,n\ge2),
\end{equation}
and the same is true for $\ex$ in place of $\sat$.
\end{theorem}

\begin{proof}[Proof of Corollary~\ref{cor:k}]
Let $T_k$ be the matrix that one obtains from $I_k$ by changing the entry $(1,2)$ to $1$. For $k=3$ the corollary is a
case of Theorem~\ref{thm:ex}. Suppose that it is true for some $k\ge3$. We have $T_{k+1}=T_k\oplus1$, and $T_k$ has
the form $A\oplus1$. So for $m,n\ge k+1$ both $\sat(m,n,T_{k+1})$ and $\ex(m,n,T_{k+1})$ are equal to
\[
  (k-1)\bigl((m-1)+(n-1)-k+1\bigr)+m+n-1=k(m+n-k),
\]
which is the formula for $k+1$. The pattern with the additional one in the position $(k-1,k)$ is the mirror image of
$T_k$, and the formula is symmetric in $m$ and $n$.
\end{proof}

Now let $k=4$. We denote the upper triangular patterns with ones on the diagonal by the words
$t_{12}t_{13}t_{14}\,t_{23}t_{24}\,t_{34}$ of their entries above the diagonal. The formula in Question~\ref{q:source}
is $\sat(m,n,T)=3(m+n-3)$.

\begin{proposition}\label{prop:four}
For $42$ of the $64$ patterns there are $m,n\in\{5,6\}$ such that $\sat(m,n,T)<3(m+n-3)$. The other $22$ patterns are
the following, where the letters $a,b,c$ stand for arbitrary entries:
\begin{gather*}
  000\,ab\,c,\qquad ab0\,c0\,0,\qquad 100\,00\,1,\qquad 111\,11\,1,\\
  010\,10\,1,\quad 100\,11\,0,\qquad 011\,11\,1,\quad 111\,11\,0,\qquad 100\,11\,1,\quad 110\,10\,1 .
\end{gather*}
\end{proposition}

\begin{proof}
For each of the $42$ patterns the file \file{examples.json} that accompanies this paper contains a $T$-saturated
matrix with fewer than $3(m+n-3)$ ones: $34$ matrices with $m=n=5$, five with $(m,n)=(5,6)$, one with $(m,n)=(6,5)$,
and two with $m=n=6$. That they are saturated can be checked from the definition, and the program \file{verify.py}
does this. Here are two of them, for the patterns $101\,10\,1$ and $100\,10\,1$:
\begin{equation}\label{eq:few}
  \begin{pmatrix}1&1&0&0&1\\1&1&1&0&0\\1&0&1&1&0\\1&1&0&1&1\\1&1&1&1&1\end{pmatrix}
  \text{ for }\begin{pmatrix}1&1&0&1\\0&1&1&0\\0&0&1&1\\0&0&0&1\end{pmatrix},\qquad
  \begin{pmatrix}1&1&1&0&1&1\\1&1&1&0&0&1\\1&0&0&1&1&1\\1&1&1&1&0&0\\1&1&0&0&1&1\\1&1&1&0&1&1\end{pmatrix}
  \text{ for }\begin{pmatrix}1&1&0&0\\0&1&1&0\\0&0&1&1\\0&0&0&1\end{pmatrix}.
\end{equation}
The first one has $18$ ones and the second one $26$, while $3(m+n-3)$ is $21$ and $27$.
\end{proof}

The first two groups in Proposition~\ref{prop:four} are the patterns $1\oplus T'$ and $T'\oplus1$, where $T'$ is one
of the eight matrices \eqref{eq:T}. They have two patterns in common, so there are $14$ of them. The next two patterns
are their own mirror images, and the second line consists of three pairs of mirror images.

We listed all saturated matrices for all $64$ patterns and small $m,n$ with a program. For each of the $22$ patterns
we found $\sat(m,n,T)=3(m+n-3)$ for all $m,n$ with $4\le m,n\le8$ and $mn\le42$. If $m=4$ or $n=4$, this is true for
all $64$ patterns in this range. For some of the other patterns the values are much smaller than the formula. For
$T=100\,01\,1$ they are $19$, $21$, $23$ and $23$ for $(m,n)=(5,5)$, $(5,6)$, $(5,7)$ and $(6,6)$, where the formula
gives $21$, $24$, $27$ and $27$.

\begin{question}\label{q:four}
Let $T$ be one of the $22$ patterns in Proposition~\ref{prop:four}. Is $\sat(m,n,T)=3(m+n-3)$ for all $m,n\ge4$?
\end{question}

For $000\,00\,0$, $100\,00\,0$ and $000\,00\,1$ this is true by \eqref{eq:BC} and Corollary~\ref{cor:k}. For the first
two groups it would follow from Theorem~\ref{thm:main} if \eqref{eq:FK} were true for all triangular matrices $P'$
with ones on the diagonal. We do not know whether it is. The proof in \cite{FK} uses that the last one of $P'$ is
alone in its row and in its column. For $k\ge5$ and most patterns nothing seems to be known.

\section{Programs}\label{sec:programs}

Two programs accompany this paper, together with the file \file{examples.json}, which contains the matrices of the
paper. They are written in Python, need no other packages, and run for less than a minute each.

The zeros of a $T$-saturated matrix are exactly the minimal sets of cells that meet every copy of $T$ in the full
$m\times n$ matrix. The program \file{verify.py} lists these sets. In this way it finds all saturated matrices for the
eight patterns \eqref{eq:T} and for $15$ sizes, among them $5\times5$, $4\times6$ and $3\times7$. For each of these
matrices it tests the number of ones and the statements about $L$, $U$, $D$, $\Gamma$, $f_x$, $e_y$ and $S$ from which
the lower bound follows. It also checks the matrices of the paper, Corollary~\ref{cor:k} for $k=4$ and $m,n\le5$, the
$42$ matrices of Proposition~\ref{prop:four}, and the values for the other $22$ patterns if $m=n=5$.

The program \file{second\_check.py} shares no code with the first one. It goes through all $2^{mn}$ matrices of nine
sizes up to $5\times5$, for the upper and the lower triangular patterns, and finds the same numbers of saturated
matrices. Then it tests the steps of the proof for about $2000$ larger saturated matrices with up to $10$ rows and
$11$ columns. A third program, \file{four\_rows.cpp}, gave the values for $k=4$ in Section~\ref{sec:large}. No
computation is used in the proofs of the theorems.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author
takes full responsibility for the contents.

\end{document}